\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,microtype,geometry,xcolor,fancyhdr}
\definecolor{ink}{HTML}{192E45}
\definecolor{sea}{HTML}{006962}
\definecolor{rust}{HTML}{993C21}
\definecolor{line}{HTML}{B9CFCE}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=false,pdftitle={200 Questions on Graph and Tensor Isomorphism},pdfauthor={David Ganz},pdfsubject={Graph and tensor isomorphism},pdfdisplaydoctitle=true]{hyperref}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\F}{\mathbb F}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\here}[1]{\hyperlink{Q#1}{\textsf{\textbf{Q#1}}}}
\newcommand{\smallcap}[1]{{\sffamily\bfseries\footnotesize\color{sea}#1}}
\newcommand{\bighead}[1]{{\par\raggedright\color{ink}\sffamily\bfseries\fontsize{22}{25}\selectfont #1\par}\vspace{10pt}}
\newcommand{\subhead}[1]{\par\vspace{10pt}{\color{sea}\large\sffamily\bfseries #1\par}\vspace{4pt}}
\newcommand{\running}{A guide to the questions}
\newcommand{\topic}[4]{\clearpage\renewcommand{\running}{#2}\pdfbookmark[1]{#1. #4}{t#1}\hypertarget{T#1}{}\smallcap{#1\quad / \quad #3}\par\vspace{9pt}\bighead{#4}}
\newcommand{\problem}[4]{\par\vfill\vspace{6pt}\noindent\begin{minipage}{\linewidth}
{\color{line}\hrule height .45pt}\vspace{7pt}
\hypertarget{Q#1}{}\makebox[0pt][l]{\sffamily\bfseries\large\color{sea}Q#1}\hspace*{15mm}\begin{minipage}[t]{\dimexpr\linewidth-15mm\relax}
\leavevmode{\color{ink}\sffamily\bfseries\large #3}\hfill#2\par\vspace{3pt}#4\end{minipage}
\end{minipage}\par}
\newcommand{\q}[3]{\problem{#1}{}{#2}{#3}}
\newcommand{\lit}[3]{\problem{#1}{\textcolor{rust}{\footnotesize\sffamily\bfseries CITED}}{#2}{#3}}
\newcommand{\entry}[4]{\par\vspace{5pt}\hyperlink{T#1}{\makebox[24mm][l]{\sffamily\bfseries #2}#3\hfill{\sffamily #4}}\par\vspace{4pt}{\color{line}\hrule height .35pt}}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Invitation}{invitation}
\smallcap{PROBLEM COLLECTION\quad / \quad JANUARY 2027}
\par\vspace{14pt}
{\raggedright\sffamily\bfseries\color{ink}\fontsize{27}{31}\selectfont
200 Questions on\\Graph and Tensor Isomorphism\par}
\vspace{9pt}
{\large\sffamily David Ganz\par}
\vspace{18pt}{\color{sea}\hrule height 1.3pt}\vspace{13pt}
\smallcap{ABSTRACT}\par\vspace{5pt}
Can an algorithm that compares two graphs give a single graph a canonical labeling? Can ordinary changes of basis detect whether three changes of determinant one will suffice? Can the sign of a vertex permutation be read from the determinants of a tensor isomorphism? We collect 200 questions in forty groups of five, moving from graph refinement through finite groups and alternating forms to tensor orbits, their closures and the fields over which comparisons exist. Three examples illustrate the distinctions. We flag questions with an explicit antecedent in the literature and invite answers, counterexamples and references by question number.
\par\vfill
\subhead{An invitation to answer one question}
A proof, a counterexample or a reference answering even one question is welcome. In a reply or public note, please cite the title and question number, state which hypotheses you use and give a theorem number or a checkable argument. If the statement needs a repair, a small example showing why is especially useful. For an algorithm, give the input representation, the cost and the output it actually returns.
\par\vfill
\subhead{Where to begin}
\textbf{For graph theorists.} Try \here{10} on tournaments or \here{29} on graphs on a torus. Both ask how much knowing the shape of the input saves.\par\medskip
\textbf{For algebraists.} Try \here{71} on a missing direction in a space of alternating forms, or \here{176} on cubic curves without a rational flex.\par\medskip
\textbf{For complexity theorists.} Compare \here{3}, \here{51} and \here{102}. In each case a successful algorithm must make the same choice on two inputs it never sees together.\par\medskip
\textbf{For a bridge between the subjects.} Try \here{183}. Can the parity of a graph isomorphism be read as a product of three determinants?
\par\vfill
{\color{line}\hrule}\vspace{9pt}
{\small \textcolor{rust}{\sffamily\bfseries CITED}\quad A source explicitly raises the problem or a close version. Unmarked entries include both familiar problems and exploratory proposals. We found no complete answer to these formulations in the sources consulted. No claim of priority or universal open status is intended. A citation in the surrounding text supplies context. Recent preprints are cited as reports and may change.\par}
\vspace{12pt}
\hyperlink{guide}{\sffamily\bfseries Browse all 200 questions}\hfill\hyperlink{examples}{\sffamily\bfseries Three worked examples}

\clearpage\pdfbookmark[0]{Question index 1}{idx0}
\hypertarget{guide}{}\bighead{Question index \hfill 1--100}
A canon is a representative of an orbit chosen consistently across inputs. Unless specified, GI compares finite simple undirected graphs by vertex permutations. Group tables and groups given by generators have different input sizes. Click any row for the five questions.\par\vfill
\subhead{A\quad Graphs and permutations\hfill\small Page}
\entry{A1}{1--5}{What can a yes or no answer buy?}{5}
\entry{A2}{6--10}{Permutations given by generators}{6}
\entry{A3}{11--15}{Width, rank and excluded subdivisions}{7}
\entry{A4}{16--20}{When all pairs look alike}{8}
\entry{A5}{21--25}{Parallel and changing inputs}{9}
\entry{A6}{26--30}{How many coordinates identify a graph?}{10}
\entry{A7}{31--35}{How expensive is the tuple test?}{11}
\entry{A8}{36--40}{Small witnesses for unequal counts}{12}
\entry{A9}{41--45}{When a common change of basis suffices}{13}
\entry{A10}{46--50}{Planar contractions and quantum symmetry}{14}
\vfill
\subhead{B\quad Groups and alternating forms\hfill\small Page}
\entry{B1}{51--55}{One table per group}{15}
\entry{B2}{56--60}{How shallow is table comparison?}{16}
\entry{B3}{61--65}{What a short tuple can see}{17}
\entry{B4}{66--70}{When a group fits on a few letters}{18}
\entry{B5}{71--75}{One relation away from a graph}{19}
\entry{B6}{76--80}{The data hidden by polarization}{20}
\entry{B7}{81--85}{What the Pfaffian forgets}{21}
\entry{B8}{86--90}{The first exceptional symmetry}{22}
\entry{B9}{91--95}{Finding landmarks in random spaces}{23}
\entry{B10}{96--100}{Which groups escape the main term?}{24}
\vfill
\clearpage\pdfbookmark[0]{Question index 2}{idx2}
\bighead{Question index \hfill 101--200}
TI compares dense three-way arrays under independent invertible linear maps in the three ordered slots. A cube has three equal sides. A tensor is concise when each flattening has full row rank with the singled-out slot on rows. Finite fields use a prime in binary and a defining irreducible polynomial.\par\vfill
\subhead{C\quad Tensor orbits and their limits\hfill\small Page}
\entry{C1}{101--105}{Beyond the decision bound}{25}
\entry{C2}{106--110}{Exact comparison over the complex numbers}{26}
\entry{C3}{111--115}{The true size of an order reduction}{27}
\entry{C4}{116--120}{Refuting a false isomorphism}{28}
\entry{C5}{121--125}{Comparing closures instead of orbits}{29}
\entry{C6}{126--130}{How large a matrix test is needed?}{30}
\entry{C7}{131--135}{What the determinant remembers}{31}
\entry{C8}{136--140}{When the infinitesimal symmetries are known}{32}
\entry{C9}{141--145}{Local unitary comparison}{33}
\entry{C10}{146--150}{How far away is a limiting tensor?}{34}
\vfill
\subhead{D\quad Determinants and witnesses\hfill\small Page}
\entry{D1}{151--155}{Can ordinary equivalence see a volume form?}{35}
\entry{D2}{156--160}{The last determinant on a cube}{36}
\entry{D3}{161--165}{Finding a determinant inside a matrix space}{37}
\entry{D4}{166--170}{How expensive is a volume invariant?}{38}
\entry{D5}{171--175}{The fields over which a witness appears}{39}
\entry{D6}{176--180}{Rational comparisons and local evidence}{40}
\entry{D7}{181--185}{Encoding graphs without losing their maps}{41}
\entry{D8}{186--190}{What does a weighted witness cost?}{42}
\entry{D9}{191--195}{The polytope of possible answers}{43}
\entry{D10}{196--200}{Can one certificate survive?}{44}
\vfill
\clearpage
\pdfbookmark[0]{Three worked examples}{worked}
\hypertarget{examples}{}\bighead{What survives a change of coordinates?}
Let a group $G$ act on objects $T$. Write $G_T$ for the stabilizer and $\mathrm{Iso}(T,U)$ for the transporter $\{g:gT=U\}$. If $g_0T=U$, then
\[
 \mathrm{Iso}(T,U)=g_0G_T,\qquad
 \delta(\mathrm{Iso}(T,U))=\delta(g_0)\delta(G_T)
\]
for every homomorphism $\delta$ on $G$. Indeed $gT=U$ exactly when $g_0^{-1}g$ fixes $T$. A decision gives nonemptiness. The two formulas show what more one learns from a map and the symmetries of its source.
\par\vfill
\subhead{1\quad A graph with no edges \hfill\here{186}}
Every permutation of the $n$ vertices is a witness. There are $n!$ of them. Give the assignment $i\mapsto j$ weight $X_{ij}$, multiply along each witness and sum. The answer is $\sum_{\pi\in S_n}\prod_i X_{i,\pi(i)}=\mathrm{per}(X)$. One can decide equivalence of two such graphs by comparing their sizes. Even a complete description of their symmetry groups leaves a substantial arithmetic problem when weights vary independently \cite{DVal}.
\par\vfill
\subhead{2\quad One unused coordinate \hfill\here{151}}
In ordinary tensor isomorphism (TI), $G=\prod_{i=1}^3\GL(V_i)$ acts by $g_1\otimes g_2\otimes g_3$. Special-linear TI imposes $\det g_i=1$ separately. Over $\F_3$ the one-entry tensors $1$ and $2$ are ordinarily equivalent but special-linearly distinct. Yet ordinary TI reduces to special-linear TI over any field.
\par\smallskip
Add one unused coordinate in each slot. Each map $g_i$ extends by the scalar $(\det g_i)^{-1}$. Conversely the image of the mode-$i$ flattening into $V_i$ is intrinsic, since changes in the other two slots merely precompose the flattening by an invertible map. A padded comparison therefore identifies the two original images. Extend these restrictions to invertible maps between the original spaces by choosing complements. They carry the original tensor to its target because it lies in the tensor product of its three images, as is seen in bases adapted to those images. No invertible upper-left block was assumed.
\par\vfill
\subhead{3\quad Many fields of first appearance \hfill\here{173}}
For distinct primes $p,r$ compare the multiplication tensors of the following two algebras over $\F_2$, with superscripts denoting direct powers.
\[
 \F_{2^{pr}}\times\F_2^{pr}\qquad\text{and}\qquad
 (\F_{2^p})^r\times(\F_{2^r})^p .
\]
An isotopy $h(xy)=f(x)g(y)$ of commutative unital algebras yields an isomorphism $h/h(1)$. Indeed $h(x)=f(x)g(1)=f(1)g(x)$ makes $f(1),g(1)$ units by surjectivity and gives $h(x)h(y)=h(xy)h(1)$. Over an extension of degree $e$, a degree-$s$ factor splits into $\gcd(s,e)$ factors of degree $s/\gcd(s,e)$ by the cycles of Frobenius to the $e$th power on its embeddings. The lists therefore agree exactly when $p\mid e$ or $r\mid e$. Taking products for $k$ disjoint pairs of primes imposes all $k$ conditions, since a surviving degree $pr$ occurs nowhere on the right. There are $2^k$ minimal successful degrees under divisibility, one choice from every pair.

\clearpage\pdfbookmark[0]{A. Graphs and permutations}{ptA}
\topic{A1}{Graphs and permutations}{QUESTIONS 1--5}{What can a yes or no answer buy?}
Take finite simple undirected graphs on $n$ vertices, with no prescribed order on the vertices. A canon is a labeled copy on $[n]$ identical for isomorphic inputs. A rigid graph has only the identity automorphism. Babai obtained quasipolynomial time for GI \cite{ABabai}. Hajiaghayi and JafariRaviz report successively sharper bounds \cite{AHJ,AHJ2}, and Ye reports $2^{O((\log n)^2/(\log\log n)^{1/4})}$ \cite{AYeTime}. Kaled reports that one batch of decision queries suffices to recover a witness \cite{AKaled}. Even the least map between two given labelings depends on both labelings. Can the decision bit lead to a consistent choice across an entire orbit?
\q{1}{Polynomial time}{Is GI in deterministic polynomial time? A concrete intermediate target is $2^{O((\log n)^{2-\epsilon})}$ for some absolute $\epsilon>0$. Such a saving would have to survive the recursive calls on auxiliary permutation actions, if that approach is used.}
\q{2}{Certifying different orbits}{Is graph nonisomorphism in $\mathrm{NP}$? Seek a polynomial-length certificate with deterministic polynomial-time verification on every pair. One useful test is whether a certificate can exclude all ways to match two large vertex orbits without listing the possible bijections.}
\q{3}{From comparison to canon}{Can a deterministic polynomial-time machine with a GI decision oracle canonize every graph? The choice of representative is free. In particular, no lexicographic optimization over the set of all labelings is required.}
\q{4}{Detecting any motion}{Is there a deterministic polynomial-time many-one reduction from GI to deciding whether a single graph has a nonidentity automorphism? For connected inputs, a swap of the components of their disjoint union would suffice, but internal automorphisms can give false positives.}
\q{5}{Isolating a unique map}{Can one reduce GI in deterministic polynomial time to GI on pairs of rigid graphs by a single query, with rigidity guaranteed on both outcomes? Every positive output would then admit exactly one permutation witness.}
\topic{A2}{Graphs and permutations}{QUESTIONS 6--10}{Permutations given by generators}
In string isomorphism the input supplies two colorings of a set of $n$ points and generators for a subgroup $\Gamma\leq S_n$. We seek an element taking one coloring to the other. GI uses the action of $S_m$ on unordered pairs. General generators need have no visible interpretation as vertex relabelings. Babai's algorithm handles this setting \cite{ABabai}. Neuen treats even families of subsets under restrictions on the composition factors \cite{AHyper}. Here $N$ is the bit length including all generators and explicitly listed data.
\q{6}{Eliminating generators}{Does string isomorphism reduce to GI by a deterministic polynomial-time many-one reduction? A positive answer could use information from both strings. Realizing the given group exactly as the action on distinguished graph vertices is a stronger demand.}
\q{7}{Without alternating factors}{Can string isomorphism be solved in $N^{O(1)}$ time whenever no composition factor of $\Gamma$ is an alternating group $A_m$ with $m\geq 5$? This allows simple groups of Lie type of unbounded rank and unrestricted towers of extensions.}
\q{8}{Moving sets of sets}{Suppose every composition factor embeds into $S_d$. Can one decide whether $\Gamma$ carries one explicitly listed hypergraph to another in $d^{O(\log\log(d+3))}N^{O(1)}$ time? Require a uniform exponent of $N$ even for edges of unbounded size.}
\q{9}{Choosing the same representative}{Can one compute a canonical member of the $\Gamma$-orbit of a binary string in $N^{O(\log\log N)}$ time? The output must be independent of the generator list as well as the input string within the orbit.}
\q{10}{Tournaments}{Is isomorphism of tournaments, orientations of complete graphs, decidable in polynomial time? Neuen reports $n^{O(\log\log n)}$ time \cite{ATourn}. Each automorphism group has odd order since an involution would reverse an edge. Neither group is supplied.}
\topic{A3}{Graphs and permutations}{QUESTIONS 11--15}{Width, rank and excluded subdivisions}
A rank decomposition places the vertices at the leaves of a subcubic tree. Each edge cuts the leaves into two sets. The largest binary rank of the adjacency matrices across these cuts is the width, minimized to give rank-width. A different measure, twin-width, successively merges parts of a singleton partition down to one part. Minimize the maximum number of parts $Y\ne X$ for which $X\times Y$ contains both edges and nonedges, over all stages and parts $X$. Recent work separates useful ranges for these measures \cite{ASieb,ATwin}. The questions give no decomposition to the algorithm.
\q{11}{Single exponential in rank}{Can graphs of rank-width at most $k$ be canonized in $2^{O(k)}n^{O(1)}$ time? Siebertz reports $2^{O(k^2)}n^{O(1)}$ \cite{ASieb}. A boundary of rank $k$ has at most $2^k$ distinct rows but may admit vastly more choices of basis.}
\q{12}{Combining two cut spaces}{Does $(2k+O(1))$-dimensional Weisfeiler--Leman refinement identify every graph of rank-width $k$ among all graphs? Kalampakas reports a bound of $3k+1$ for $k\geq 1$ \cite{AProfile}. Can one avoid naming three bases at a branching node?}
\q{13}{Two mixed neighbors}{Is there a fixed dimension of Weisfeiler--Leman refinement that distinguishes any two nonisomorphic graphs of twin-width at most two? Heinrich et al.\ give a positive result at one and a negative result at four \cite{ATwin}.}
\q{14}{Three mixed neighbors}{Is there a polynomial-time many-one reduction from unrestricted GI to GI on graphs of twin-width at most three? A reduction supplying the two contraction sequences as additional witnesses would pinpoint how symmetry can survive a very narrow sequence of merges.}
\q{15}{Avoiding a subdivision}{Can one canonize graphs containing no subdivision of $K_h$ in $h^{O(\log\log h)}n^{O(1)}$ time for $h\geq 3$? Ye reports $h^{O(\log h)}n^{O(1)}$ \cite{AYe}. This would also speed up canonization with a bound on maximum degree.}
\topic{A4}{Graphs and permutations}{QUESTIONS 16--20}{When all pairs look alike}
A strongly regular graph is regular, with constant numbers of common neighbors for adjacent pairs and for distinct nonadjacent pairs, respectively. Consequently the usual pair refinement cannot separate two such graphs with the same parameters. Recent preprints \cite{AProbes,ANovo} report logarithmic upper bounds on the dimension needed for identification and matching orders of growth on families of examples. Dbouk et al.\ also propose a faster isomorphism algorithm \cite{ASRG}. The gap between identification by local tests and efficient recovery of a permutation is particularly visible here.
\q{16}{Beyond logarithmic tuples}{Is there a deterministic polynomial-time isomorphism test for strongly regular graphs? Aim to improve the $n^{O(\log\log n)}$ bound proposed in \cite{ASRG}. A useful answer would explain how to compare two graphs without enumerating all possible images of a logarithmic base.}
\q{17}{Canonical representative}{Can one canonize all strongly regular graphs in $n^{O(\log\log n)}$ time? Choosing a short tuple that exposes the vertices of one graph does not by itself supply an invariant way to select the resulting labeled adjacency matrix.}
\q{18}{How many coordinates?}{What is $\limsup_{n\to\infty}D(n)/\log_2 n$, where $D(n)$ is the largest Weisfeiler--Leman dimension among strongly regular graphs of order at most $n$? A sharp value would distinguish the cost of full identification from particular lower-bound constructions.}
\q{19}{Balanced spectra}{Is the Weisfeiler--Leman dimension bounded by an absolute constant on conference graphs, with parameters $(4t+1,2t,t-1,t)$ in the order size, degree, adjacent count, nonadjacent count? These graphs have equally large nonprincipal eigenspaces.}
\q{20}{Algebra versus permutations}{Is there a fixed number $k$ of variables for which invertible-map equivalence \cite{AIM} using all prime characteristics distinguishes every nonisomorphic pair of strongly regular graphs? The logarithmic lower bounds for ordinary tuple refinement invite a test of the same examples with simultaneous similarity.}
\topic{A5}{Graphs and permutations}{QUESTIONS 21--25}{Parallel and changing inputs}
An update can destroy a canonical labeling even if it merely joins two components. Datta et al.\ show how to maintain planar GI in dynamic first-order logic \cite{ADyn}. Here $\mathrm{DynFO}$ allows polynomial-size auxiliary relations updated by fixed first-order formulas after each single-edge insertion or deletion, starting with empty graphs on fixed domains and the usual built-in order and arithmetic. All updates preserve the promise. Static parallel computation faces a related question about depth. Levet et al.\ give $\mathrm{TC}^2$ canonization at each fixed rank-width \cite{AParallel}.
\lit{21}{A dynamic canon}{Can one maintain a canonical labeled adjacency relation for a planar graph in $\mathrm{DynFO}$? Require the same output on isomorphic current graphs, independently of insertion histories. This is the canonization question raised in \cite[Section 10]{ADyn}.}
\lit{22}{Moving separators}{For every fixed $k$, is GI on graphs of treewidth at most $k$ maintainable in $\mathrm{DynFO}$ \cite[Section 10]{ADyn}? No tree decomposition accompanies the updates. A single inserted edge may invalidate an entire chain of candidate separators.}
\q{23}{Parallel sparse symmetry}{Is GI for graphs of maximum degree three in logspace-uniform $\mathrm{NC}$, with polynomial size and polylogarithmic depth? Long chains of dependent decisions about stabilizers are a useful test even when every local branching choice is binary.}
\q{24}{Uniform dependence on width}{Can rank-width-$k$ graphs be canonized by circuits of size $f(k)n^{O(1)}$ and depth $f(k)(\log n)^{O(1)}$ with bounded fan-in? Require one construction using $f(k)+O(\log n)$ workspace on input $(1^n,k)$ for some computable $f$.}
\q{25}{Memory for a basis}{At each fixed rank-width, can a deterministic logspace transducer compute a canon? Its read-only input is just the adjacency matrix. In particular the transducer has to recover choices of separators or their equivalents while emitting the output.}
\topic{A6}{Graphs and permutations}{QUESTIONS 26--30}{How many coordinates identify a graph?}
Use joint $k$-dimensional Weisfeiler--Leman refinement ($k$-WL) for $k\geq2$. Start with equality and adjacency on ordered tuples. Retain the old color and record the multiset, over vertices $v$, of vectors of the $k$ colors obtained by replacing each coordinate in turn by that same $v$. Compare stable color histograms with shared color names. Use ordinary neighbor color refinement at $k=1$. The WL dimension of $G$ is the least $k$ distinguishing it from every nonisomorphic graph. Schneider and Schweitzer obtain the upper bound $3n/20+o(n)$ \cite{ADim}.
\q{26}{The extremal density}{What is the limsup of the maximum WL dimension of an $n$-vertex graph divided by $n$? A useful benchmark is to settle whether a dimension of $n/10+o(n)$ always suffices, or whether a family exceeds this coefficient.}
\q{27}{Paying for symmetry}{Does restricting the maximum WL dimension at each order to rigid graphs leave the limsup unchanged? A construction eliminating automorphisms while losing $o(n)$ in dimension and adding $o(n)$ vertices would be particularly informative about the origin of hard instances.}
\q{28}{Minors and variables}{Is every graph excluding $K_h$ as a minor identifiable with $O(h^2)$ coordinates? The quadratic scale allows for sparse examples on a constant times $h^2$ vertices with too few edges to contain the minor. Compare the surface bounds in \cite{AGenus}.}
\q{29}{One handle}{What is the largest WL dimension of a graph embeddable on the torus? The orientable bound in \cite{AGenus} gives seven. A recent preprint gives two in the planar case \cite{APlane}. Which new configurations actually require more coordinates?}
\q{30}{Recognizing success}{Can one decide in polynomial time whether an uncolored graph has WL dimension at most two? Lichter et al.\ handle bounded color classes in several regimes \cite{AIdentify}. Here a single stable diagonal color may contain every vertex.}
\topic{A7}{Graphs and permutations}{QUESTIONS 31--35}{How expensive is the tuple test?}
A refinement round describes a dependency, even when an implementation never explicitly constructs that round. D\"oring and Neuen report an $O_k(n^{k-1})$ bound on rounds to stabilization for $k\geq2$ \cite{ARounds}. Curticapean et al.\ give matching lower bounds for $k\geq3$ via implicit parity systems and also study the cost of deciding distinguishability by multitape Turing machines \cite{AParity}. The latter question permits shortcuts that never assign a name to each tuple. Use explicit adjacency matrices and a word RAM with logarithmic word size for the algorithmic time targets below.
\q{31}{The cost of pairs}{For some $\epsilon>0$, can one compute the stable $2$-WL partition on all ordered pairs in deterministic $O(n^{3-\epsilon})$ time? The partition may use arbitrary integer names. A fast computation of one round still leaves the cost of subsequent splits.}
\q{32}{Skipping the tuple table}{For each fixed $k\geq3$, is the single bit of $k$-WL distinguishability computable in deterministic time $n^{k-1+o(1)}$? This would avoid even one scan of all $k$-tuples. The case $k=3$ asks for almost quadratic time.}
\q{33}{Space for refinement}{For fixed $k\geq3$, can one decide $k$-WL distinguishability in $n^{k+1+o(1)}$ deterministic time with only $n^{k-1+o(1)}$ working words? The challenge is to retain enough information about earlier splits to avoid costly recomputation.}
\q{34}{Long computations in cubic graphs}{Are there pairs of connected cubic graphs on $n$ vertices each whose first different $3$-WL histograms occur after $\Omega(n^2)$ rounds? Seek infinitely many orders. A simulation must control shortcuts created by the replacement of high-degree vertices.}
\q{35}{The leading constant}{What is the limsup of the worst stabilization time of $2$-WL on uncolored $n$-vertex graphs divided by $n$? Count strict refinement rounds. The bound $5(n-1)$ in \cite{ARounds} gives one end of the comparison.}
\topic{A8}{Graphs and permutations}{QUESTIONS 36--40}{Small witnesses for unequal counts}
Write $\hom(F,G)$ for the number of adjacency-preserving vertex maps from $F$ to $G$. A witness for $G,H$ has different counts into the two targets. The count is a contraction of adjacency arrays with equality constraints at vertices. Restricting $F$ to treewidth at most $k$ gives precisely $k$-WL distinguishability \cite{ADell}. Even small targets can require huge witnesses \cite{ASize,AParity}. Another restriction, clique-width at most $k$, builds $F$ using $k$ labels, disjoint union, relabeling and complete joins between distinct labels \cite{ADense}.
\q{36}{The last logarithm}{For each fixed $k\geq3$, can every pair of $n$-vertex graphs distinguishable by $k$-WL be separated by a treewidth-at-most-$k$ witness on $2^{O_k(n^{k-1})}$ vertices? This removes $\log n$ in the exponent of the upper bound in \cite{AParity}.}
\q{37}{One spare coordinate}{For fixed $k\geq2$, do some $k$-WL distinguishable pairs still require superpolynomial witness size when treewidth $k+1$ is allowed? Extra room in a decomposition could permit a shorter expression for the same separation.}
\q{38}{A universal list}{For fixed $k\geq2$, can one choose $n^{O_k(1)}$ graphs of treewidth at most $k$ whose counts distinguish every $k$-WL distinguishable pair on $n$ vertices? Allow arbitrarily large test graphs, chosen before seeing the targets. Require each test graph to be connected.}
\q{39}{Dense tests}{Is equality of all homomorphism counts from cographs, the graphs of clique-width at most two, $\mathrm{PSPACE}$-hard under polynomial-time many-one reductions? The decidability proof in \cite{ADense} works with colors on tuples of subsets of vertices.}
\q{40}{Strictness for dense tests}{For every $k\geq2$, are there two targets agreeing on all counts from graphs of clique-width at most $k$ but differing on a count at width $k+1$? A graph of large clique-width need not supply an independent count.}
\topic{A9}{Graphs and permutations}{QUESTIONS 41--45}{When a common change of basis suffices}
Write $\mathrm{IM}_{k,P}$ for invertible-map equivalence with $k$ variables and prime characteristics $P$ \cite{AIM}. In tuple refinement this compares families of color matrices under simultaneous similarity over each field. Write $\mathrm{PC}_p$ for polynomial calculus over $\mathbb F_p$ applied to Boolean entries of a proposed permutation, with unit row and column sums and zero products for pairs violating equality or adjacency. A refutation derives $1$ by linear combinations and multiplication by variables. Its degree is the largest total degree used. See \cite{APC} for the comparison of these tests.
\lit{41}{Simulating a proof}{For every prime $p$ and degree $d$, is there a $k=k(p,d)$ such that a degree-$d$ $\mathrm{PC}_p$ refutation always implies separation by $\mathrm{IM}_{k,\{p\}}$? This is the graph version of the simulation question in \cite[Section 6]{APC}.}
\q{42}{Simulating a basis test}{Conversely, for every prime $p$ and $k$, does separation by $\mathrm{IM}_{k,\{p\}}$ imply a $\mathrm{PC}_p$ refutation of degree bounded only by $p,k$? This asks whether bounded-degree equations detect the failure of a simultaneous change of basis.}
\q{43}{All characteristics at once}{Are there $\epsilon>0$ and infinitely many orders $n$ admitting nonisomorphic graphs equivalent under $\mathrm{IM}_{\lfloor\epsilon n\rfloor,P}$ for $P$ the set of all primes? The fixed-variable obstruction in \cite{ALimit} motivates asking how much dimension is lost in encoding it.}
\q{44}{One pair for every field}{For infinitely many $n$, are there two nonisomorphic rigid strongly regular graphs of the same parameters on $n$ vertices requiring polynomial calculus degree $\Omega(\log n)$ simultaneously over every prime field? Berkholz and Grohe obtain simultaneous hardness for general graphs \cite{ABG}. Compare the rigid examples in \cite{AProbes}.}
\q{45}{Restricting degree in the graph}{Does $\mathrm{IM}_{k,P}$ for some fixed $k$ and $P$ all primes decide GI on connected graphs of maximum degree three? This tests whether the algebra of small local permutations permits a bounded-variable description of all the required consistency conditions.}
\topic{A10}{Graphs and permutations}{QUESTIONS 46--50}{Planar contractions and quantum symmetry}
For a class $\mathcal C$ write $G\sim_{\mathcal C} H$ when the two targets agree on every homomorphism count from $\mathcal C$. For planar sources this is quantum isomorphism in the commuting-operator model \cite{AQuantum}, an undecidable relation \cite{AAtserias,ANPA}. Replacing planar sources by intersection graphs of curves in the plane gives a stronger relation \cite{AString}. Recent papers report that every proper minor-closed source class misses some nonisomorphic pairs, yet adding a forbidden source need not increase distinguishing power \cite{AWeak,AStrong}. Which restrictions preserve the difficulty of comparison?
\q{46}{Sparse targets}{Is quantum isomorphism in this model decidable when both targets have maximum degree three? The restriction concerns the inputs. The planar graphs used to test them may have arbitrary degree and size.}
\q{47}{A width bound on the targets}{Is there a fixed $b$ such that deciding quantum isomorphism on targets of treewidth at most $b$ is undecidable? A negative answer could follow from algorithms whose dependence on $b$ is unrestricted.}
\q{48}{One surface beyond the plane}{Is $\sim_{\mathcal C}$ undecidable for $\mathcal C$ the graphs embeddable on the torus? Planar sources are included, yet any reduction must keep the positive instances indistinguishable by the additional tests available on the handle.}
\q{49}{A quantitative minor theorem}{Is there a polynomial $p$ such that for every $h\geq3$ two nonisomorphic graphs on at most $p(h)$ vertices agree on all counts from graphs excluding $K_h$ as a minor? Seek small explicit pairs sharpening the existence theorem in \cite{AWeak}.}
\q{50}{Exact feasibility}{For every fixed level of the Navascu\'es--Pironio--Ac\'in hierarchy for quantum graph isomorphism, can one decide feasibility deterministically in polynomial bit time? Kar et al.\ give a randomized algorithm \cite{ANPA}. An additive approximation leaves the boundary case unresolved.}
\clearpage\pdfbookmark[0]{B. Groups and alternating forms}{ptB}
\topic{B1}{Groups and alternating forms}{QUESTIONS 51--55}{One table per group}
A multiplication table labels the $N$ elements of a finite group by arbitrary integers. Qiao and Zhang report a polynomial-time algorithm returning the coset of all isomorphisms between two such groups \cite{BQZ}. A catalogue needs something different. Opening a single table should produce a representative that every future copy will match, without access to the catalogue. Recent work on canonical presentations of solvable groups \cite{BCan} and parallel labelling via direct products \cite{BDec} suggests two possible entry points. Here a canonical table may use any fixed convention.
\q{51}{The catalogue problem}{Can a deterministic algorithm output a canonical multiplication table for every group in time polynomial in $N$? The choice of representative must depend only on the abstract group. A labelling map to that representative may depend on the input.}
\q{52}{Choosing extension classes}{Given a group table with a designated elementary abelian normal subgroup $A$, can one canonize the pair in polynomial time using any canonization oracle restricted to quotients of $G/A$? This isolates the choice of compatible action and cohomology data \cite{BExt}.}
\q{53}{Canonical commutator coordinates}{Is there a polynomial-time canonical presentation for groups of class two and odd prime exponent, expressed directly as generators of the abelianization and ordered commutator coordinates? The challenge is to choose both bases when many decompositions of the commutator tensor compete.}
\q{54}{Two operations}{Can finite associative rings with identity be canonized in time polynomial in their cardinality from their addition and multiplication tables? Zhang, Wang and Zhuang obtain the isomorphism coset \cite{BRing}. A useful test is a local ring with radical $J$ satisfying $J^3=0$.}
\q{55}{Near-linear comparison}{Can one decide isomorphism for all valid group tables deterministically in $N^2(\log N)^{O(1)}$ bit operations? Dietrich and Wilson reach this scale on a density-one set of orders \cite{BDW}. Prime powers probe what a density statement can miss.}
\topic{B2}{Groups and alternating forms}{QUESTIONS 56--60}{How shallow is table comparison?}
Use binary labels for table entries and promise that both tables describe groups of order $N$. Grochow, Karde\c{s} and Levet give quasipolynomial-size depth-three circuits and lower bounds at depth two \cite{BGKL}. Their upper bound guesses a series of subgroups and checks how the factors fit together. A smaller circuit could exploit overlap among these guesses. Unless uniformity is specified, allow a different circuit for each $N$. Boolean depth counts unbounded fan-in AND and OR layers, with negations on inputs.
\lit{56}{The third layer}{Must depth-three circuits deciding group isomorphism have superpolynomial size \cite[Question 7.2]{BGKL}? The additional layer allows many proposed descriptions of a group to share the same local tests. A bound that only counts full descriptions would miss that sharing.}
\lit{57}{Abelian witnesses}{Even on promised abelian inputs, must every disjunctive normal form for isomorphism have superpolynomial size \cite[Question 7.3]{BGKL}? A term is a certificate consisting of specified table bits. Its cost depends on how many relabellings it certifies at once.}
\lit{58}{The price of rejection}{Is a conjunctive normal form of size at least $N^{\Omega((\log N)^2)}$ necessary for group isomorphism \cite[Question 7.1]{BGKL}? Here each falsified clause has to rule out every possible isomorphism. The target exponent reflects the scale of descriptions of class-two groups.}
\q{59}{Threshold gates}{Is isomorphism of groups of class two and exponent $3$ decidable by logspace-uniform constant-depth, polynomial-size threshold circuits? This case permits direct use of vector spaces. Recovering the action on the centre from a multiplication table still involves choices of coordinates.}
\q{60}{Space for extensions}{Does deterministic logarithmic space suffice for table isomorphism when both groups are semidirect products of an abelian normal subgroup by an elementary abelian group of coprime order? Levet's parallel algorithm \cite{BLev} suggests trying to recompute small code comparisons instead of storing them.}
\topic{B3}{Groups and alternating forms}{QUESTIONS 61--65}{What a short tuple can see}
In version II of counting Weisfeiler--Leman refinement for groups, a tuple starts with the isomorphism type of the subgroup it generates, marked by that tuple \cite{BWL,BInv}. Dimension is the tuple length required to distinguish a group from every nonisomorphic rival. For every fixed odd prime $p$, Chen and Li exhibit class-two groups of exponent $p$ requiring dimension $\Omega(\log N)$ \cite{BChen}. Their construction hides the discrepancy of a trace equation until sufficiently many directions are tested together. The shape of the commutator tensor could place limits on this effect.
\q{61}{The binary case}{What is the least nonnegative integer $c$ for which class-two groups of exponent four with elementary abelian centre of order $2^c$ and elementary abelian central quotient can require dimension $\Omega(\log N)$? Determine first whether $c=3$ can suffice. Compare the binary construction in \cite[Section 8]{ANovo}.}
\q{62}{No singular slices}{For fixed odd prime $p$, is dimension bounded on class-two groups of exponent $p$ for which every nonzero functional on $G'$ induces a nonsingular commutator form on $G/Z(G)$? This removes the low-rank slices used to mark subspaces in many constructions.}
\q{63}{Rigid but indistinguishable}{Can dimension $\Omega(\log N)$ occur at fixed odd prime exponent $p$ and class two even when $Z(G)=G'$ and every automorphism acts by a scalar on $G/G'$? Local consistency would then persist despite the absence of global projective symmetries.}
\lit{64}{Explicit test matrices}{For fixed odd prime $p$, can one deterministically construct eight $d$ by $d$ matrices $A_i$ over $\F_p$ in polynomial time such that every $T$ satisfies $\min_\lambda\mathrm{rank}(T-\lambda I)\leq 16\max_i\mathrm{rank}(TA_i-A_iT)$? This would make the rank comparison in \cite[Lemma 2.1 and \S6]{BChen} explicit.}
\lit{65}{Every proof field}{Can the same nonisomorphic class-two group pairs require $N^{\Omega(\log N)}$ distinct monomials in polynomial calculus over every field, using the table-isomorphism equations of \cite[\S6]{BChen}? Their construction combines two primes using a larger solvable group.}
\topic{B4}{Groups and alternating forms}{QUESTIONS 66--70}{When a group fits on a few letters}
Suppose generators are given as permutations of $s$ letters. The problem here is abstract group isomorphism, so an isomorphism need not respect the displayed action. Measure time in the total encoding length $L$. Grochow, Johnson and Levet prove GI-hardness for this representation even in the absence of abelian normal subgroups \cite{BFit}. At the nilpotent end, compare the efficient genus-two tests in \cite{BGenus} with tensor reductions for compactly described groups \cite{BComplete,BLinear}. A faithful action of small degree can impose strong restrictions on the possible commutators.
\q{66}{Small orbits}{For fixed odd prime $p$, is abstract isomorphism of permutation groups of class two and exponent $p$ with every orbit of size at most $p^2$ polynomial-time reducible to GI? Different orbits can see overlapping quotients of the same commutator map.}
\q{67}{Measuring the action}{Given the commutator map on $G/Z(G)$ and $\dim (Z(G)/G')$ of a class-two exponent-$p$ group for a fixed odd prime $p$ and a unary bound $s$, is it NP-complete to decide whether a faithful permutation action of degree at most $s$ exists? Compare the efficient constructions for groups with no abelian normal subgroups in \cite{BRep}.}
\q{68}{Without a radical}{Can abstract isomorphism for permutation groups having no nontrivial abelian normal subgroup be decided in quasipolynomial time in $L$? The permutation action on the simple factors of the socle is a natural starting point. It may forget how automorphisms are coupled across those factors.}
\q{69}{Compact witnesses}{Do nonisomorphic permutation groups of class two and exponent three always admit certificates of nonisomorphism verifiable deterministically in polynomial time in $L$? The refutations of Chen and Li \cite{BMatch} depend on the group order, which can be exponential in the permutation degree.}
\q{70}{Cost of the derived group}{For fixed odd prime $p$, can isomorphism of permutation groups of class two and exponent $p$ be decided in $p^{O(c)}L^{O(1)}$ time for $|G'|=p^c$? Trying every linear map on the commutator subgroup incurs a quadratic exponent before the tuple test begins.}
\topic{B5}{Groups and alternating forms}{QUESTIONS 71--75}{One relation away from a graph}
Write $\mathrm{Alt}(V)=\bigwedge^2 V^*$ for the alternating bilinear forms on $V=\F_p^n$, with $p$ a fixed odd prime. Compare subspaces by a common change of basis of $V$ (congruence). A graph $X$ on $n$ vertices gives the space $S_X$ spanned by $e_i^*\wedge e_j^*$ over its edges. This is a particularly transparent source of commutator tensors \cite{BHQ,BGraph}. Even the counts of common totally isotropic subspaces, on which every form vanishes, reflect graph combinatorics \cite{BIso}. A single linear relation can obscure which generators came from edges.
\q{71}{Losing one coordinate}{Is congruence for hyperplanes of graphical spaces polynomial-time reducible to GI? The input supplies the graph and the equation on each side. A valid congruence may fail to extend to a congruence of the two ambient graphical spaces.}
\q{72}{Recovering the graph}{For connected cubic graphs $X$ of girth tending to infinity, does a uniformly random hyperplane of $S_X$ determine $X$ up to isomorphism with probability $1-o(1)$? Only the congruence class of the hyperplane is given, and rivals may be any cubic graphs.}
\q{73}{One extra form}{Can arbitrary alternating space congruence be reduced in polynomial time to congruence of spaces $S_X+\langle A\rangle$ with one additional alternating matrix $A$? An extra form allows dense interactions, even when each edge generator has rank two.}
\q{74}{Recognizing a near miss}{Given just a basis for $S\subseteq\mathrm{Alt}(V)$, can one decide in polynomial time whether some change of basis makes $S$ a hyperplane of a graphical space? The missing direction must be recovered jointly with a coordinate system supporting the edges.}
\q{75}{Counting abelian subgroups}{Do there exist arbitrarily large pairs of nonisomorphic connected cubic graphs of increasing girth for which the numbers of common totally isotropic $k$-spaces of their graphical spaces agree for every $k$ over every finite extension of $\F_p$? This tests a whole family of subgroup statistics at once.}
\topic{B6}{Groups and alternating forms}{QUESTIONS 76--80}{The data hidden by polarization}
Let $V=\F_2^n$ and $W=\F_2^m$. A quadratic map $Q:V\to W$ has polar map $B(x,y)=Q(x+y)+Q(x)+Q(y)$. This is the relationship between squaring and commutation when $V=G/\Phi(G)$ and the Frattini subgroup $W=\Phi(G)$ is central and elementary abelian \cite{BTwo}. Fix $B$. All its refinements form an affine space over $\mathrm{Hom}(V,W)$. The pairs $(g,h)$ of invertible maps satisfying $B(gx,gy)=hB(x,y)$ act on that space by $Q\mapsto hQg^{-1}$. Even choosing a useful origin can expose new structure.
\q{76}{Ordered canonical forms}{With the basis of $W$ fixed, can one compute a canonical representative of $Q$ under input changes in deterministic time polynomial in $n+m$? Compare the independent left and right actions for matrix tuples in \cite{BQS}. Polarization ties those two actions together.}
\q{77}{How much symmetry survives?}{Suppose $m=n$, $B$ has zero radical and its values span $W$. What is the largest possible probability over a uniform refinement that some nonidentity pair preserves it? Identifying asymptotically extremal polar maps would quantify how well random squares separate commutator symmetries.}
\q{78}{Prescribing the quotient}{Given generators for $H\leq\GL(W)$, can one decide in polynomial time whether some refinement has projected stabilizer exactly $H$? Here $H$ is promised to lie in the projection of the stabilizer of $B$.}
\q{79}{Scalar tests}{For which $B$ do the scalar isometry types of $\ell Q$, indexed by $\ell\in W^*$, determine every refinement up to an input change preserving $B$? The individual scalar tests allow different changes of variables. The issue is whether a common one exists.}
\q{80}{The cost of forgetting squares}{Let a decision oracle compare arbitrary binary alternating maps under independent input-space and output-space basis changes. Can one compare quadratic maps in polynomial time using only queries of input dimension at most $n+O(1)$ and output dimension at most $m+O(1)$?}
\topic{B7}{Groups and alternating forms}{QUESTIONS 81--85}{What the Pfaffian forgets}
Choose independent alternating matrices $A_1,\ldots,A_m$ of size $2d$ over a fixed odd prime field. Their span $S$ determines the homogeneous polynomial $P_A(x)=\mathrm{Pf}(\sum_i x_iA_i)$ up to a scalar and linear substitution. Indeed congruence by $g$ multiplies the Pfaffian by $\det g$. For $m=3$ a smooth plane curve comes with extra bundle data \cite{BBeau,BBK}. The groups arising from smooth cuboids illustrate how geometry and automorphisms interact \cite{BMS}. A comparison based only on the polynomial must account for the size of its fibres.
\q{81}{One equation, many groups}{For $m=3$, what is the largest number of congruence classes of spans realizing a single smooth plane curve of degree $d$, up to projective equivalence over $\F_p$? Determine the leading asymptotic of its base-$p$ logarithm as $d$ grows.}
\q{82}{Rational representations}{Given a smooth plane curve over $\F_p$ of sufficiently large degree $d$, can one construct in polynomial time in $d$ a linear Pfaffian representation over $\F_p$ of size $2d$ whose cokernel bundle is geometrically stable? Stability excludes constructions from pairs of line bundles.}
\q{83}{Generic reconstruction}{Over $\mathbb C$, what is the least fixed $m\geq 3$ for which the projective class of $P_A$ determines a general $m$-space $S$ up to congruence for all sufficiently large $d$? Here general means on a dense Zariski open subset of the Grassmannian.}
\q{84}{Moving the variables}{Over the fixed prime field, is congruence decidable in polynomial time in $d+m$ when $P_A$ defines a geometrically integral hypersurface with trivial geometric projective automorphism group? A unique alignment of the polynomial variables, if one exists, still has to be found.}
\q{85}{Beyond pencils}{For $m=3$, what is the asymptotic number of congruence classes with $P_A(x)\neq 0$ at every nonzero $x\in\F_p^3$? This counts spaces in which every rational nonzero slice is nonsingular. Compare the two-dimensional enumeration in \cite{BLM}.}
\topic{B8}{Groups and alternating forms}{QUESTIONS 86--90}{The first exceptional symmetry}
Take $V=\F_q^n$, with $q$ a fixed prime power, and choose an $m$-space $S$ uniformly in $\mathrm{Alt}(V)$. Write $H_S$ for its stabilizer in $\mathrm{PGL}(V)$ and $D=\binom n2$. The quotient removes the inevitable scalars. Average orders of automorphism groups control orbit enumeration \cite{BBL}, while extra symmetries can complicate the search for an isometry \cite{BLQ}. These can tell different stories. For instance, a common radical vector $v$ gives a whole family of symmetries $I+v f$ for $f\in V^*$ vanishing on $v$.
\q{86}{The conditional law}{For $m=3$, what is the limiting distribution of the isomorphism type of $H_S$ given $H_S\neq 1$? In particular, does this distribution remain concentrated on bounded orders? Both semisimple and unipotent symmetries must be accounted for.}
\q{87}{Near-scalar exceptions}{Set $m=n$. Given $H_S\neq 1$, does the probability tend to one that it contains a class represented by $I+R$ with $\mathrm{rank}(R)=1$? This asks which symmetries account for the rare failures of rigidity at linear dimension.}
\q{88}{Second moments}{For each fixed $m\geq 3$, what is the leading asymptotic of $\mathbb E[(|H_S|-1)^2]$? A first moment sums fixed-space counts for individual elements. Pairs require estimating the spaces invariant under the group they generate, including pairs sharing a common radical.}
\q{89}{Invisible stabilizers}{As $n$ grows with $m=3$, what is the probability that $H_S=1$ but the projective stabilizer after extension to $\overline{\F}_q$ has a nonidentity point? Determine the exponential rate or prove eventual impossibility. Rational uniqueness alone cannot detect this event.}
\q{90}{Infinitesimal symmetry}{Uniformly for $3\leq m\leq D-3$, what is the sharp probability of a nonscalar solution $X$ to $X^{\mathsf T}A+AX\in S$ for every $A\in S$? This linear test measures infinitesimal symmetries, including ones that might fail to give a rational automorphism.}
\topic{B9}{Groups and alternating forms}{QUESTIONS 91--95}{Finding landmarks in random spaces}
Take independently sampled uniform alternating forms $A_1,\ldots,A_m$ on $\F_q^n$ at fixed $q$ and let $S$ be their span. A common isotropic $r$-space is an $r$-dimensional subspace on which all the restrictions vanish. Each fixed candidate survives with probability $q^{-m\binom r2}$. Comparing this with the size of the Grassmannian suggests where to look for short lists of distinguished subspaces. Random groups and random alternating tensors supply different tests of this idea \cite{BES,BMeth}. A short list becomes useful for isomorphism only if one can find its members.
\lit{91}{At the critical dimension}{Fix $m\geq 3$, put $n=r+m(r-1)/2$, and let $r$ grow through admissible integers. Does the number of common isotropic $r$-spaces converge in law to a Poisson variable of mean $\prod_{i\geq 1}(1-q^{-i})^{-1}$, as conjectured in \cite[Conjecture 8.1]{BMeth}?}
\q{92}{Locating one witness}{For $m=3$ at this same balance, conditional on existence, can one find a common isotropic $r$-space in randomized polynomial time in $n$ with probability $1-o(1)$? A successful search selects a large block of simultaneous zeros without trying a basis of the ambient space.}
\q{93}{A basis of small rank}{For $m=n$ condition on $S\ne0$ and let $a(S)$ be the least $t$ for which the forms of rank at most $t$ in $S$ span $S$. What is the limiting law, along subsequences if necessary, of $a(S)$ minus the minimum nonzero rank? This measures the cost of extending one extremal slice to a basis.}
\q{94}{Telling lines apart}{With $m=\lfloor n/2\rfloor$, label each line $L\leq V=\F_q^n$ by the rank histogram of the forms in $S$ whose radical contains $L$. Refine the label by adjoining the multiset of labels of lines $M$ with $A(L,M)=0$ for every $A\in S$. Do a bounded number of rounds separate all lines with high probability?}
\q{95}{Typical canonical forms}{For $m=n$, can a deterministic procedure in time polynomial in $n$ output a canonical congruent space on a $1-o(1)$ fraction of inputs? Require success on every copy of a successful space and allow an explicit failure signal elsewhere. The target here is polynomial in the vector space dimension. Compare \cite{BLQ}.}
\topic{B10}{Groups and alternating forms}{QUESTIONS 96--100}{Which groups escape the main term?}
Count isomorphism classes, each with weight one. Su and Xia \cite{BSX} and Li and Qiao \cite{BLQEnum} give strong concentration results for finite groups. For fixed prime $p$ and order $p^a$, the overwhelming majority have central elementary abelian Frattini subgroup $\Phi(G)$ \cite{BSX}. In this range the extension data live on vector spaces. For odd $p$, the commutator gives an alternating map and the $p$th powers give a linear map. For $p=2$ these data combine in a quadratic map. The next terms in the count can involve groups outside this model.
\q{96}{The first missing layer}{Fix $p$. What is the limit, if it exists, of $-a^{-2}\log_p\Pr[\Phi(G)\nsubseteq Z(G)]$ for a uniformly random isomorphism class of order $p^a$? A sharp answer would measure the first cost of allowing a nontrivial action on the Frattini subgroup.}
\q{97}{The first higher exponent}{With the same distribution, what is the asymptotic ratio of the number of groups with central Frattini subgroup of exponent $p^2$ to the number with central elementary abelian Frattini subgroup? Determine the leading term in the logarithm. This isolates the cost of leaving vector spaces while retaining centrality.}
\q{98}{Typical exceptions}{Condition on $\Phi(G)\nsubseteq Z(G)$. Does $|[G,\Phi(G)]|=p$ hold with probability tending to one? A positive answer would concentrate this exceptional population on extensions where a single new central coordinate carries all commutators with the Frattini subgroup.}
\q{99}{Exact sampling}{At fixed odd prime $p$, can one sample an exactly uniform isomorphism class of class-two exponent-$p$ groups of order $p^a$ in expected time polynomial in $a$, returning commutator coordinates? A uniformly sampled tensor weights a class by its orbit size. Rare large stabilizers can matter for exact sampling.}
\q{100}{Exact enumeration}{At fixed odd prime $p$, can one compute in time polynomial in $a$ the exact number of class-two exponent-$p$ group types of order $p^a$? An algorithm must aggregate the contributions of changes of basis on alternating forms. Even an asymptotic with exponentially small relative error may conceal many classes \cite{BBL}.}
\clearpage\pdfbookmark[0]{C. Tensor orbits and their limits}{ptC}
\topic{C1}{Tensor orbits and their limits}{QUESTIONS 101--105}{Beyond the decision bound}
For $a\times b\times c$ arrays over a finite field of order $q$, Qiao and Zhang report a $q^{O(a+b+c)}$ decision algorithm \cite[Theorem 1.2]{BQZ}. Fixing the third group to act trivially changes the problem. Then the slices form an ordered tuple of matrices, for which Qiao and Sun give polynomial-time canonical forms under the left and right actions \cite{BQS}. What should the comparison cost when the slices can also mix? Below, $q$ is fixed, the arrays are dense, and a canonical form must select an actual member of each orbit.
\lit{101}{The linear exponent}{Is there a $q^{o(n)}$ algorithm for isomorphism of $n\times n\times n$ tensors, as asked in \cite[Section 1.6]{BQZ}? The savings must hold on every input. In particular, one cannot afford to list all possible images of a single nonzero vector.}
\q{102}{Choosing coordinates}{Can one compute a canonical form of an $n\times n\times n$ tensor in $q^{O(n)}$ time? A decision procedure can branch on one of the inputs. A canonical choice has to be consistent even when many branches survive and the initial bases change.}
\q{103}{Rectangular cost}{For $m$ independent $n\times n$ slices with $m\le n$, can one achieve $q^{O(m)}n^{O(1)}$ decision time? Enumerating all slice changes costs up to $q^{m^2}$ trials. The regime $m\asymp\sqrt n$ would distinguish the proposed bound from either elementary enumeration or a linear exponent in $n$.}
\q{104}{Space for the recursion}{Is $q^{O(n)}$ time compatible with polynomial space for deterministic decision on cubes? Counting all stored coset representatives and subproblem data matters here. A depth-first traversal only resolves the issue if each node can also be processed within the space bound.}
\q{105}{Proofs of inequivalence}{Does finite-field tensor nonisomorphism admit polynomial-length certificates with deterministic polynomial-time verification? The certificate can depend on both inputs. This asks for a witness even on pairs with the same stabilizer order and identical ranks in every corresponding flattening.}
\topic{C2}{Tensor orbits and their limits}{QUESTIONS 106--110}{Exact comparison over the complex numbers}
Two arrays with rational entries can lie on the same complex orbit without any conveniently written change of basis. To apply Koiran's theorem \cite{CKoiran}, introduce a matrix and its inverse in each mode, impose the cubic transport equations and clear denominators. This puts the decision problem in $\mathrm{AM}$ under the generalized Riemann hypothesis. The system has extra structure. Once a solution is chosen, all solutions are obtained by composing with stabilizers. Can that structure replace either the arithmetic hypothesis or the interaction? Complexity here counts bits, including the input coefficients.
\lit{106}{Two-sided protocols}{Is complex tensor isomorphism in $\mathrm{AM}\cap\mathrm{coAM}$ \cite[Section 1.6]{BQZ}? Seek unconditional protocols. A central case for inequivalence is a pair with distinct orbits of the same dimension whose closures meet at a nonzero tensor.}
\q{107}{A classical witness}{Is complex three-tensor isomorphism in $\mathrm{NP}$? One promising form of a positive answer would certify the existence of a point on the transporter without spelling out every entry of that point in a common number field.}
\q{108}{A trivial stabilizer quotient}{Is there a deterministic polynomial-time algorithm on cubes when each stabilizer consists precisely of scalar triples whose product is one? The projective comparison, if it exists, is then unique. This removes ambiguity of the answer while retaining the cost of locating an isolated solution.}
\q{109}{Compressing a solution}{For equivalent nonzero tensors whose stabilizer modulo scalar triples is connected, can one always specify a transporter by a polynomial-size arithmetic circuit over $\mathbb Q$, also allowing gates that select a root of a nonzero univariate polynomial with previously computed coefficients? Charge for constant bit lengths and list all coefficients at each root gate.}
\q{110}{How many components?}{For complex $n\times n\times n$ tensors, what is the largest number of connected components of an ordinary stabilizer? For the diagonal tensor the simultaneous permutations already give $n!$ components. Is the maximum bounded by $C^n n!$ for an absolute $C$, or can several independent factorial contributions coexist?}
\topic{C3}{Tensor orbits and their limits}{QUESTIONS 111--115}{The true size of an order reduction}
In an order reduction each input tensor has $d$ modes of length $n$ and all mode groups act independently. The output is a single ordinary three-tensor. The classification and complexity reductions of \cite{CFGS,BComplete,BLinear} suggest counting the full rectangular box, including zeros. For instance, collecting four modes into groups of sizes $2,1,1$ gives the right entry count immediately, but allows an arbitrary invertible map on the paired mode. The extra entries used to enforce the original symmetry can dominate the data \cite[Section 7]{CGOrder}.
\q{111}{Four into three}{For rational inputs compared over $\mathbb C$, is there a polynomial-time map of individual order-four tensors to ordinary three-tensors with $(1+o(1))n^4$ entries that preserves and reflects isomorphism? Require rational outputs on rational inputs. The output may have very unequal mode lengths, fixed for each $n$.}
\q{112}{Unbounded partitions}{Is there a polynomial-time reduction to ordinary TI removing arbitrary prescribed block decompositions in all three modes of an $n$-cube with all side lengths at most $n+o(n)$ over every field? Allowed input maps preserve each block separately. The number of blocks may grow with $n$, beyond the fixed-block regime of \cite{BLinear}.}
\q{113}{Uniformity in the order}{For each fixed $n\ge2$ as $d\to\infty$, can one attain at most $(1+o(1))n^d$ entries over every field by a construction using only coordinates and constants $0,1,-1$? Require time polynomial in the dense input length and one construction valid in every characteristic.}
\q{114}{Exact symmetries}{Can one reduce order four to three over $\mathbb C$ with $O(n^4)$ entries so that every stabilizer, modulo the scalar kernel of its ambient action, is preserved up to algebraic group isomorphism? Extra continuous symmetries on auxiliary coordinates would then have to disappear.}
\q{115}{Preserving limits}{Can an order-four reduction over $\mathbb C$ be given by polynomial maps of polynomial circuit size with $O(n^4)$ output entries that also preserve and reflect membership of one tensor in the other's orbit closure and preserve its local singularity type up to smooth factors? Require isomorphic completed local rings after adjoining finitely many formal variables on either side.}
\topic{C4}{Tensor orbits and their limits}{QUESTIONS 116--120}{Refuting a false isomorphism}
Write the cubic equations $B=(X\otimes Y\otimes Z)A$ and impose two-sided matrix inverse equations using fresh variables. Polynomial calculus (PC) derives $1=0$ from inconsistent equations by linear combinations and multiplication by variables. Degree is the largest total degree encountered. Galesi, Grochow, Pitassi and She prove linear degree lower bounds and introduce PC with the rule $UV=I\Rightarrow VU=I$ for square polynomial matrices \cite{CPC}. Use their conventions. Unless stated otherwise, omit field equations and test inconsistency over the algebraic closure.
\lit{116}{Inversion for free}{For every field, do some $n\times n\times n$ pairs still require degree $\Omega(n)$ in PC with the inversion rule \cite[Conjecture 1.7]{CPC}? The rule applies to derived matrix equations as well as the original unknowns, so ordinary PC bounds need not transfer.}
\lit{117}{Dependence on rank}{When both tensors have rank at most $r$, does PC refutation degree admit a polynomial bound in $r$ alone \cite[Open Question 7.1]{CPC}? Here rank counts simple summands. The issue is the growth in $r$ of the degree needed inside the reduced format.}
\q{118}{A typical pair}{For two independently and uniformly sampled binary $n$-cubes, viewed over $\mathbb C$, what is the typical minimum PC degree, taking the value infinity on equivalent pairs? In particular, does it diverge in probability? Such a bound would concern tensors without a planted combinatorial instance.}
\lit{119}{The binary exception}{Over the two-element field, now adjoining $x^2=x$ for every variable, what is the exact minimum degree for each inequivalent pair of tensors of slice rank one \cite[Section 1.1]{CGBin}? Each tensor is a vector in one mode times a matrix in the other two.}
\q{120}{Tight worst case}{Is $O(n)$ degree always enough for ordinary PC on inequivalent complex $n$-cubes? A positive answer would match the known order of the lower bound. A superlinear example should identify which information about a transporter survives after linear-degree consequences have been exhausted.}
\topic{C5}{Tensor orbits and their limits}{QUESTIONS 121--125}{Comparing closures instead of orbits}
Every ordinary three-tensor degenerates to zero under its full product of general linear groups. To obtain a meaningful intersection test, let a space and its dual occur together. Write $\mathrm{TOCI}$ for the polynomial-time many-one closure of tests of orbit closure intersection on fixed finite lists of tensor products of spaces and duals under products of general linear groups \cite{CLW}. Dimensions vary. Take rational input and complex Zariski closures. For example, on $\mathrm{End}(V^{\otimes k})$ a single $g$ acts by conjugation with $g^{\otimes k}$.
\lit{121}{The first balanced case}{Is intersection for $\mathrm{End}(V^{\otimes2})$ complete for $\mathrm{TOCI}$ \cite[Question I.12]{CLW}? Two incoming and two outgoing indices suffice for a general two-site operator, but the same basis change acts at both sites. This precludes treating it simply as unstructured matrix conjugacy.}
\q{122}{Symmetric powers}{Is intersection on $\mathrm{End}(\mathrm{Sym}^3 V)$ under the induced action of $\GL(V)$ already complete for $\mathrm{TOCI}$? This sharpens \cite[Question I.14]{CLW}. Encoding labels in a larger space would have to keep them recognizable even at the closed orbit in each closure.}
\q{123}{A return to equality}{Does every problem in $\mathrm{TOCI}$ reduce in polynomial time to ordinary complex three-tensor isomorphism? A concrete target for the reduction is intersection on $\mathrm{End}(V^{\otimes4})$, a complete case in \cite{CLW}. The input can have large nonclosed orbits.}
\q{124}{A return to limits}{Does ordinary complex three-tensor isomorphism reduce in polynomial time to a problem in $\mathrm{TOCI}$? The obstruction for a map applied separately to each input is continuity along degenerations. A reduction allowed to read the two inputs jointly has more freedom.}
\q{125}{Certifying intersection}{Is $\mathrm{TOCI}$ contained in $\mathrm{NP}$? In the presence of nonclosed orbits, exhibiting a single invertible transformation is too restrictive. Can short certificates certify a common limit even when writing its coordinates and the two limiting curves separately would be expensive?}
\topic{C6}{Tensor orbits and their limits}{QUESTIONS 126--130}{How large a matrix test is needed?}
Let $A=(A_1,\ldots,A_m)$ be square complex slices of size $n$. Set $r_k=\max_X\mathrm{rank}(\sum_i A_i\otimes X_i)/k$ with $X=(X_i)$ a tuple of $k\times k$ complex matrices. The supremum is noncommutative rank. Each $r_k$ survives arbitrary changes of slice basis. For $n\ge2$, size $n-1$ suffices \cite{CDM,CIQS}. A recent refinement \cite{CIw} allows size $s\ge1$ if all but one coefficient have rank at most $s$. The distinction between finding a witness for each input and fixing tests for all inputs is crucial here.
\q{126}{The square-root scale}{Does some $k=O(\sqrt n)$ always attain the supremum? The lower-bound constructions of \cite{CDM} make the scale meaningful. Even when the supremum equals $n$, it is the first invertible blow-up that matters, irrespective of what happens at later sizes.}
\q{127}{A three-dimensional space}{Can three independent slices force the least sufficient $k$ to grow as $\Omega(\sqrt n)$? A construction in this range would achieve the general lower-bound scale with only three variables. Any encoding that reduces the number of variables must also count its increase in matrix size.}
\q{128}{Low rank after a basis change}{Let $b(s)$ be the supremum of the least sufficient $k$ over all sizes and spaces admitting a basis with all but one matrix of rank at most $s$. Is $b(s)=o(s)$? This asks whether the linear upper bound in \cite{CIw} can be improved uniformly in the ambient size.}
\q{129}{Universal substitutions}{Can a deterministic polynomial-time algorithm, given $n,m$, list polynomially many rational substitutions at sizes $k\le n$ that exhibit an invertible blow-up for every tuple of noncommutative rank $n$? Compare the role of explicit invariant families in \cite{CFS}. No substitution may depend on the input entries.}
\q{130}{Separating two tuples}{If some substitution distinguishes two ordered tuples by the value of $\det(\sum_i A_i\otimes X_i)$, must one of size $O(n)$ suffice? The same substitution is made on both sides. This asks for degree $O(n^2)$ in the matrix entries, strengthening the separation bounds in \cite{CDSep}.}
\topic{C7}{Tensor orbits and their limits}{QUESTIONS 131--135}{What the determinant remembers}
For independent slices $A_i$ of size $n$ the equation $\det(\sum_{i=1}^m x_iA_i)=0$ defines a hypersurface in $\mathbb P^{m-1}$ whenever the determinant is nonzero. Use complex coefficients and keep multiplicities. A presentation means the matrix of linear forms, initially modulo constant left and right changes. Even a smooth cubic surface has 72 such classes \cite{CBK}. The sheaf attached to a presentation retains information lost by the determinant \cite{BBeau}. General finiteness results for ordinary and symmetric presentations \cite{CRV,CBR} raise more quantitative problems.
\q{131}{The largest smooth fiber}{How fast can the number of inequivalent linear presentations of one smooth degree-$n$ surface in $\mathbb P^3$ grow with $n$? Take the maximum over surfaces admitting a presentation. Controlling this maximum would quantify the most ambiguity a smooth determinant can hide from a four-slice comparison.}
\q{132}{A quartic test case}{What is the exact largest number of distinct tensor orbits of linear presentations lying above a fixed projective isomorphism class of smooth quartic surfaces in $\mathbb P^3$? Allow all four variables to mix. A surface with many presentations may also identify many of them by automorphisms.}
\q{133}{Exceptional fibers}{For $n\ge5$, what is the codimension, in the space of four-slice presentations with smooth determinant surface, of the closure of the locus admitting another presentation inequivalent to both the given one and its transpose? This would measure how frequently an extra choice appears before variable changes.}
\q{134}{Symmetric reconstruction}{Is there a deterministic algorithm using polynomially many bit operations to decide whether a rationally specified smooth plane curve of variable degree admits a symmetric linear presentation over $\mathbb Q$? Take its dense equation as input. Existence of a complex presentation leaves the arithmetic of the presenting bundle unresolved.}
\q{135}{Recovering the lost distinction}{For two left-right inequivalent presentations of the same smooth determinant surface, must the polynomials $\det(\sum_i A_i\otimes X_i)$ differ for some $2\times2$ matrix substitution, after normalizing their scalar determinants to agree? A counterexample would exhibit missing information beyond the scalar equation even under smoothness.}
\topic{C8}{Tensor orbits and their limits}{QUESTIONS 136--140}{When the infinitesimal symmetries are known}
Fix a finite field of characteristic greater than three. For a trilinear form $T$, let $L(T)$ consist of triples $(X,Y,Z)$ satisfying
$T(Xu,v,w)+T(u,Yv,w)+T(u,v,Zw)=0$
identically. Its densor space $D(T)$ consists of all forms $S$ with $L(T)\subseteq L(S)$. Both spaces come from linear equations. Brooksbank, Maglione and Wilson exploit this compression for important one-dimensional cases \cite{CBMW}. The comparison still involves Lie algebra conjugacy \cite{CGro}. Assume each form is concise, meaning that no nonzero vector annihilates it in any slot.
\q{136}{A dimension parameter}{Can isomorphism be decided in time $f(d)N^{O(1)}$ for a computable $f$, with $d$ the larger densor dimension and $N$ the input length? Even when the compressed space contains few points, it takes work to compare the algebras that defined it.}
\q{137}{A radical of square zero}{Does general tensor isomorphism reduce to instances with $\dim D(T)=1$ where $L(T)$ contains a noncentral ideal $J$ with pairwise products zero in every slot and $L(T)/J$ a sum of a central algebra and split simple classical factors? This tests the effect of one nilpotent layer.}
\q{138}{The remaining action}{Given two forms with exactly the same $L$, can one decide in polynomial time whether its normalizer in the product of the three general linear groups moves one to the other, assuming $L$ acts completely reducibly and each slot is multiplicity-free? The normalizer itself is not supplied.}
\q{139}{Recovering generators}{When $D(T)$ is a line, can generators for the stabilizer of $T$ be computed in polynomial time with an oracle for ordinary tensor isomorphism over the same field? The oracle returns one bit per call. The output must account for every component that has a rational point.}
\q{140}{Recognizing a large compression}{How fast can densor dimension grow for cubes of side at most $n$ with each slot absolutely irreducible under $L(T)$ and with $[L(T),L(T)]$ a split simple classical Lie algebra? An asymptotic bound would locate the worst remaining multiplicity among tensors with strong infinitesimal symmetry.}
\topic{C9}{Tensor orbits and their limits}{QUESTIONS 141--145}{Local unitary comparison}
Replace the three general linear groups by unitary groups, with entries of the input in $\mathbb Q(i)$. The resulting problem concerns changes of orthonormal bases, as in the comparison of pure quantum states. The reduction from unitary to ordinary tensor isomorphism is known \cite{Classical,CLW}. A useful first test is the spectrum of each matrix $M_jM_j^*$, where $M_j$ is the flattening with the $j$th index on rows. Spectral algorithms have rigorous average-case guarantees \cite{CCEMQ}. Repeated eigenvalues give a concrete way to approach the worst case.
\lit{141}{Reversing the reduction}{Does ordinary complex tensor isomorphism reduce in deterministic polynomial time to unitary tensor isomorphism \cite[Open Question 1.8]{Classical}? Allow the reduction to read both tensors. A continuous construction applied to individual tensors would have to confront the difference between compact orbits and orbits admitting proper degenerations.}
\q{142}{Double eigenvalues}{Can exact unitary comparison be decided in deterministic polynomial bit complexity when each of the three matrices $M_jM_j^*$ has eigenvalue multiplicities at most two? Even in a supplied eigenbasis, several two-dimensional choices can interact in one tensor entry.}
\q{143}{The opposite extreme}{Is unitary tensor isomorphism polynomial-time reducible to its restriction to cubes satisfying $M_jM_j^*=cI$ for all $j$ and some positive $c$? The target would have completely uninformative one-body spectra. The reduction must preserve exact rational real and imaginary coordinates.}
\q{144}{An orbit gap}{Let $\delta$ be the least Frobenius distance between the two compact orbits of inputs of total bit length $N$ and norm at most one. Is every positive $\delta$ at least $2^{-p(N)}$ for some fixed polynomial $p$? Compare quantitative separation for matrix problems in \cite{CAZ}.}
\q{145}{Smoothed comparison}{Perturb any norm-one tensor by independent complex Gaussian noise of standard deviation $0<\sigma\le1$ per entry. With probability at least $0.99$ over the perturbation, can one distinguish orbit distance at most $\epsilon$ from at least $10\epsilon$ against every target in $\mathrm{poly}(n,1/\sigma,1/\epsilon)$ real arithmetic operations on $n$-cubes?}
\topic{C10}{Tensor orbits and their limits}{QUESTIONS 146--150}{How far away is a limiting tensor?}
In a complex $n$-cube the orbit of the diagonal tensor consists exactly of concise tensors of rank $n$, by using the independent factors of a decomposition as bases. Its closure consists of tensors of border rank at most $n$, since invertible matrices are dense among all matrices. For $T$ in this closure, let $e(T)$ be the least degree of a polynomial curve through $T$ at zero whose rank is at most $n$ except at finitely many parameter values. For concise $T$ this is the error degree of \cite{CGKO}. See \cite{CDL,CGLS,CJJ} for related measures and small formats.
\q{146}{A polynomial path}{Is $e(T)$ polynomially bounded in $n$ for all concise $T$ in the closure? Interpolating at $e(T)+1$ good parameters bounds the rank by $n(e(T)+1)$. The question asks for a short deformation even when that rank estimate alone would be uninformative.}
\q{147}{Eigenspaces of dimension two}{Assume the first two slices are $I,A$, with each eigenspace of $A$ of dimension at most two. Is $e(T)$ bounded by an absolute constant for concise $T$ in the closure? This tests the relaxation suggested in \cite[Section 1.3]{CGKO} beyond the one-dimensional eigenspace theorem.}
\lit{148}{Exceptional parameters}{Can the minimum error degree for a complex three-tensor increase if the approximating curve must have rank at most the border rank at every nonzero parameter \cite[Remark 2.19 and following discussion]{CGKO}? Here allow arbitrary formats and use the border rank in place of $n$ in both definitions.}
\q{149}{One stationary factor}{What is the maximum, over concise $T$ in the closure, of the least $r$ allowing a limit $\sum_{i=1}^r u_i\otimes v_i(t)\otimes w_i(t)\to T$ with $u_i$ fixed and the other vectors Laurent polynomial? This measures the cost of partial degeneration \cite{CGLS} relative to $n$.}
\q{150}{Equivalence on the boundary}{Does general complex three-tensor isomorphism reduce in polynomial time to comparing concise cubes in this closure, each with an invertible slice and rank strictly greater than its side length? Require rational output for rational input. A positive answer would place the full classification problem on the boundary of a single familiar orbit.}
\clearpage\pdfbookmark[0]{D. Determinants and witnesses}{ptD}
\topic{D1}{Determinants and witnesses}{QUESTIONS 151--155}{Can ordinary equivalence see a volume form?}
For $T\in V_1\otimes V_2\otimes V_3$ write $G=\prod_i\GL(V_i)$ and $\delta(g)=(\det g_i)_i$. Ordinary TI uses $G$, special-linear TI uses $\ker\delta$. Both inputs have the same format. Over $\F_q$ the default reduction below is deterministic, polynomial-time, many-one and over the same field. The second opening example gives one direction. The reverse direction is the substance of \cite[Open Question 1.9]{Classical}. A change of field or a search oracle can alter the problem substantially \cite{DFields,DProduct}.
\lit{151}{The reverse inclusion}{Does special-linear TI reduce to ordinary TI in the sense of \cite[Open Question 1.9]{Classical}? Specify the field and the reduction model. Of particular interest is one uniform construction for explicit finite fields with cost polynomial in the input length including $\log q$.}
\q{152}{The first nontrivial field}{Over $\F_3$, can one encode the three determinant signs by a polynomial-time map on individual tensors whose ordinary orbits agree exactly on special-linear orbits? Here the obstruction has at most eight values, yet an arbitrary ordinary comparison may give the wrong one.}
\q{153}{A field-independent formula}{Is there a single family of polynomial-size arithmetic circuits over $\mathbb Z$, constructible in polynomial time from the dimensions, mapping individual tensors to ordinary three-tensors and reflecting and preserving special-linear equivalence over every field? The same formulas must work after arbitrary scalar extension.}
\q{154}{Cost of one fixed volume}{Is ordinary TI sufficient for the mixed action $\SL_n\times\GL_n\times\GL_n$ on cubes over $\F_q$ with $n\mid q-1$? In this regime transferring scalar weight to either unrestricted slot still changes the first determinant only by an $n$th power.}
\q{155}{Stabilizer as output}{Can one assign to each tensor $T$ a polynomial-size ordinary tensor whose algebraic stabilizer modulo the universal scalar kernel is isomorphic to $\operatorname{Stab}_{\ker\delta}(T)$, compatibly with composition of comparisons between different inputs? Require this as a group scheme over the input field, including infinitesimal symmetries.}
\topic{D2}{Determinants and witnesses}{QUESTIONS 156--160}{The last determinant on a cube}
On a cube let $\chi(g)=\prod_i\det g_i$. The triples $(aI,bI,(ab)^{-1}I)$ act trivially and have $\chi=1$. If $\gcd(n,q-1)=1$, raising a unit to $n$ is bijective. Thus when $\chi(g)=1$ one can rescale the first two maps uniquely to determinant one, and the third follows. This makes the following restricted product test especially informative. Related reductions in fixed characteristic and examples with singular slices appear in \cite{DProduct,DLayers}. The issue is enforcing the product on an unknown comparison.
\q{156}{Prime side}{For prime $n$ coprime to $q-1$, can a single ordinary TI instance decide whether a comparison with $\chi=1$ exists? Require a reduction on the promise that every contraction in each mode gives a singular matrix.}
\q{157}{Uniform compression}{Can general special-linear TI over varying finite fields be reduced to a polynomial list of the preceding product tests, all of which must pass, with sizes polynomial in the bit input? In particular, do this without bounding the characteristic in terms of the dimensions.}
\q{158}{Only scalar symmetries}{Suppose the full geometric stabilizer of the source consists just of the scalar kernel, as a group scheme. Can an ordinary TI decision oracle test $\chi=1$ in polynomial time? For an isomorphic pair there is only one product to read, even over the algebraic closure.}
\q{159}{Character image}{Given a cube, can one compute the order of $\chi(\operatorname{Stab}_G(T)(\F_q))$ in deterministic polynomial time with ordinary TI decision queries? This number measures how much freedom is available to correct a comparison. The output is an integer in binary, with no generators supplied.}
\q{160}{Short output}{Over each fixed finite field of odd characteristic, does the product test on arbitrary side-$n$ cubes admit an ordinary TI reduction on individual tensors with all three output dimensions $O(n)$? This size target would let a single-exponential bound in side length pass through the construction without changing its scale.}
\topic{D3}{Determinants and witnesses}{QUESTIONS 161--165}{Finding a determinant inside a matrix space}
Write $M(x)=\sum_{i=1}^m x_i M_i$ with $M_i$ independent $n$-square matrices. Comparisons have the form $B(fx)=hM(x)g^{-1}$. Taking determinants gives the multiplier $\det h/\det g$ when $\det M(x)$ is a nonzero polynomial. With singular slices one can try $\det(\sum_i M_i\otimes X_i)$, using $d$-square matrices $X_i$. The multiplier is then raised to $d$. Matrix semi-invariants and noncommutative rank address existence of such tests \cite{CDM,CIQS}. The variables themselves now move under $f$.
\q{161}{A moving polynomial}{When $\det M(x)$ is nonzero, can one reduce comparison with $\det h=\det g$ to ordinary TI in polynomial time over finite fields? Keep $m$ unrestricted. Merely listing the coefficients of this one polynomial can already cost more than the desired reduction.}
\q{162}{No invertible slice}{When $\det M(x)$ vanishes identically but some matrix blow-up above is invertible over the algebraic closure, is the same multiplier test reducible to TI over finite fields? A route through two coprime blow-up sizes must impose both equations on one and the same comparison.}
\q{163}{Intrinsic small test spaces}{For a matrix space of full noncommutative rank whose left-right stabilizer acts on it only by scalars, can one compute in polynomially many arithmetic operations a nonzero, equivariantly chosen subspace of polynomial dimension inside the span of the polynomials $\det(\sum_i x_i M_i\otimes Y_i)$ as the constant $d$-square matrices $Y_i$ vary, for some polynomially bounded $d$? Work over $\mathbb C$, with arithmetic circuits for a basis.}
\q{164}{A large endomorphism algebra}{For finite fields, can simultaneous determinant tests on $f,g,h$ be reduced to TI if the algebra $\{(P,Q):PM_i=M_iQ\ \forall i\}$ is local with residue field $\F_q$? Allow both its dimension and its radical length to grow, with no auxiliary slices marked \cite{DLayers}.}
\q{165}{One marked line}{If comparison must respect one specified line of invertible slices in each space, can one impose $\det f=1$ by ordinary TI over finite fields, uniformly in $m,n$? Normalizing that slice brings conjugation into view but still leaves the action on the entire label space to control.}
\topic{D4}{Determinants and witnesses}{QUESTIONS 166--170}{How expensive is a volume invariant?}
For a nonzero complex cube $T$ of side $n$ with closed $\SL_n^3$-orbit, write $a(T)$ for the order of the product character on its ordinary stabilizer. Write $S(T)$ for the positive degrees of homogeneous $\SL_n^3$-invariants nonzero at $T$. These are the period and degree questions of \cite{DPeriod}. If $f$ has degree $nk$, extracting scalar roots from each change of basis gives $f(gT)=\chi(g)^k f(T)$. Hence $a(T)\mid k$ whenever $nk\in S(T)$. The existence of a nonvanishing invariant follows from closedness and separation from zero.
\q{166}{Largest period}{What is $\limsup_{n\to\infty}(\max_T a(T))^{1/n}$? Determine it even with the extra condition that the stabilizer modulo scalars is finite. A large character image would force high degrees before any invariant could detect the input.}
\q{167}{First usable degree}{Is $\min S(T)/(n a(T))$ bounded by a polynomial in $n$? In particular, can this ratio grow exponentially for a single cube with trivial stabilizer modulo scalars? Lower bounds for simultaneous actions on several copies \cite{DLower,DPositive} require care in this comparison.}
\q{168}{Recovering the period}{Is there a deterministic algorithm, polynomial in the binary size of a rational cube promised to have closed special-linear orbit over $\mathbb C$, that computes $a(T)$? The output concerns complex symmetries. A list of rational automorphisms can miss components.}
\q{169}{Separating two orientations}{Given rational cubes on the same ordinary complex orbit but on distinct closed special-linear orbits, is there always a separating invariant given by a division-free arithmetic circuit of size polynomial in $n$, with complex constants? Large degree alone would not rule out a short circuit.}
\q{170}{A geometric reduction}{Can one map complex cubes by uniform polynomial-size arithmetic circuits into three-tensors so that, on the nonzero closed special-linear orbits, equality of those orbits is equivalent to ordinary orbit equality of the outputs, with each output having finite stabilizer modulo scalars whenever the input does?}
\topic{D5}{Determinants and witnesses}{QUESTIONS 171--175}{The fields over which a witness appears}
For tensors over $\F_q$ put
$D(T,U)=\{e\ge1:T\simeq U\text{ over }\F_{q^e}\}$, using ordinary TI. A comparison persists under field extension. For example, the multiplication tables of $\F_q\times\F_q$ and $\F_{q^2}$ give $D=2\mathbb N_{>0}$. In odd degree the second algebra stays a field and has no nonzero zero divisors, a property preserved by independent input and output maps. In even degree it splits. For a treatment via Frobenius on connected components and fixed slice number see \cite{DExt}. Keep all three dimensions variable below.
\q{171}{Smallest format}{Given distinct integers $e_1,\ldots,e_s$ with no one dividing another, what is the least possible maximum side realizing $D=\bigcup_i e_i\mathbb N_{>0}$ over $\F_2$? Seek matching asymptotic bounds already for a single large prime $e_1$, allowing unrestricted tensors.}
\q{172}{How late can descent occur?}{For cubes of side $n$ over $\F_2$ that are isomorphic over the algebraic closure, how large can $\min D$ be? In particular, is its logarithm $O(n)$? Component counts from equations in the entries of three matrices naturally involve quadratically many variables.}
\q{173}{Many incomparable degrees}{Can the number of divisibility-minimal members of $D$ reach $2^{\Omega(n)}$ on an explicit family of side-$n$ cubes over $\F_2$? The third opening example gives independent choices at the cost of a separate algebra of dimension $2pr$ for each pair of primes.}
\q{174}{Extension supplied in binary}{Can one decide $e\in D$ in polynomial time with ordinary TI queries over the base field, with time polynomial in $\log(1+e)$ as well as the original input size? Writing down an extension-field basis is unaffordable for the largest inputs.}
\q{175}{Forcing the smaller field}{For prime $p$ supplied in binary, can ordinary TI over $\F_p$ be reduced uniformly in polynomial time to ordinary TI over $\F_{p^2}$? The example above excludes direct scalar extension. A construction using tensor powers of order $p$ would have to compress them \cite[Problem 10.1]{DDescent}.}
\topic{D6}{Determinants and witnesses}{QUESTIONS 176--180}{Rational comparisons and local evidence}
Use exact rational entries in binary. Local equivalence means equivalence over $\mathbb R$ and over every $\mathbb Q_p$. In the first two questions take a $3\times3\times3$ tensor as a matrix $M$ of linear forms on the projective plane. When $\det M=0$ cuts out a smooth plane cubic $C$, let $L$ be the degree-zero line bundle on $C$ given by the cokernel of $M\colon\mathcal O(-2)^3\to\mathcal O(-1)^3$, viewed on its support. The orbit geometry leads to genus-one curves \cite{DCore}. The two boundary cases below come from \cite{DHasse}.
\lit{176}{A cubic without a rational flex}{If $C$ has no rational inflection point and $L$ is nontrivial with $L^{\otimes2}\simeq\mathcal O_C$, must any everywhere locally equivalent rational cube be ordinarily equivalent over $\mathbb Q$? See \cite[Section 11.3, Question 1]{DHasse}. A counterexample should supply actual rational matrices.}
\q{177}{Singular cubics}{Does the same local-to-global implication for ordinary TI hold for every concise rational three-cube of side three whose determinant in the specified mode is identically zero or defines a singular cubic? Separate reducible curves from irreducible nodal and cuspidal ones, and allow nonreduced schemes.}
\q{178}{Orienting a known map}{For smooth determinant cubics of side three, assume a rational ordinary comparison is given and special-linear comparisons exist locally everywhere. Must there be a rational special-linear comparison? Here the obstruction, if present, lies entirely in the determinant image of the stabilizer.}
\lit{179}{Rational oracle reduction}{Can special-linear TI over $\mathbb Q$ be decided with polynomially many adaptive ordinary TI queries over $\mathbb Q$ in polynomial bit time \cite[Problem 10.3]{DDescent}? The degrees of freedom in the stabilizer, including its components, should be unrestricted.}
\q{180}{Compressing a change of problem}{Is there a polynomial-time map on pairs over $\mathbb Q$ taking special-linear TI to ordinary TI that works simultaneously over every field extension of $\mathbb Q$? Require polynomial output bit length. Compare the computable version considered in \cite{DFields}, where dimension growth is critical.}
\topic{D7}{Determinants and witnesses}{QUESTIONS 181--185}{Encoding graphs without losing their maps}
A reduction from graphs to tensors can be judged by what becomes of a single vertex permutation. For a nonzero three-tensor write $K$ for its two-dimensional group of scalar triples of product one. Call a graph encoding \emph{faithful} if the ordinary comparisons modulo $K$ are in bijection with the graph isomorphisms, compatibly with composition. Require polynomial-time construction, encoding and decoding over the ground field. For background see the reductions in \cite{BComplete,BLinear}, the realization theorem of Milne \cite{DMilne} and the graph Lie algebras of \cite{DDere}.
\q{181}{How many coordinates?}{What is the smallest achievable worst-case maximum side for a faithful encoding of $n$-vertex graphs over $\F_2$? In particular, can one achieve $n+o(n)$? The empty graph alone requires room for the full symmetric group, even though its adjacency matrix contains no edges.}
\q{182}{Sparse encoding}{For graphs with $n$ vertices and $m$ edges can one achieve $O(n)$ side and $O(n+m)$ nonzero entries simultaneously, faithfully over every field with the same integral array reduced to the field? Ask also that coordinates can be written by a logspace transducer.}
\q{183}{Parity as volume}{Over every odd finite field, can one faithfully encode graphs by cubes of side $n+o(n)$ so that the product of the three determinants equals the sign of the decoded permutation? A volume condition would then select exactly the even comparisons, independently of scalar representatives.}
\q{184}{Closed orbits}{Can one faithfully encode graphs by rational cubes of linear side with closed special-linear orbits over $\mathbb C$ and with the same bijection on complex comparisons modulo scalars? This would put the symmetry of each finite input inside the setting of nonvanishing invariants.}
\q{185}{Quantitative separation}{Can a faithful encoding over $\mathbb R$ of polynomial side give rational unit tensors of polynomial bit size, each with all one-mode Gram matrices scalar, such that for nonisomorphic graphs the two compact orthogonal orbits have inverse-polynomial Euclidean distance? The condition concerns the worst pair of graphs.}
\topic{D8}{Determinants and witnesses}{QUESTIONS 186--190}{What does a weighted witness cost?}
For a graph $G$ on $[n]=\{1,\ldots,n\}$ put $Z_G(X)=\sum_{\pi\in\operatorname{Aut}(G)}\prod_i X_{i,\pi(i)}$. For a pair with one known comparison simply relabel the columns. At all ones this counts automorphisms. On the empty graph it is the permanent, bringing in Valiant's theory \cite{DVal}. The following questions concern polynomial families over $\mathbb Q$ with independent variables. A projection substitutes variables or field constants. Symmetries of arithmetic circuits and tests for graph equivalence are studied in \cite{DSym,DHom,DGU}. Distinguish a circuit for a fixed graph from a circuit that takes adjacency entries as variables.
\q{186}{A primitive action}{Let $G$ have the two-element subsets of $[r]$ as vertices, adjacent when their intersection has size one. Does $Z_G$ have division-free circuits of size $2^{O(r)}$? For $r\ge5$ stars are the unique largest cliques, so every automorphism comes from $S_r$. Direct summation uses $r!$ terms.}
\q{187}{Few vertices per weight}{Is the order-$r$ permanent a projection of $Z_G$ for explicit connected cubic graphs with $O(r\log r)$ vertices? A rooted traversal gives at most $3n2^n$ automorphisms on $n$ vertices, so the number of distinct monomials already forces $\Omega(r\log r)$ vertices.}
\q{188}{Less circuit symmetry}{In \here{186} take $r=2^k$ and label the ground set by $\F_2^k$. Must circuits for $Z_G$ admitting all simultaneous affine relabellings as circuit automorphisms have size $2^{\Omega(r)}$? For the full symmetric group, restricting to permutations fixing one star already exposes a symmetric permanent problem.}
\q{189}{Nearly linear simulation}{Can every $Z_G$ on $n$ vertices be obtained by substituting variables and rational constants into a permanent of order $n(\log n)^{O(1)}$? Ordinary polynomial overhead leaves open whether the cost of enforcing adjacency is nearly linear in the number of chosen assignments.}
\q{190}{Tensor witnesses}{For a tensor $T$ over $\F_2$, take the sum over stabilizing triples of the product of one distinct variable for each 1-entry in the triple, indexed by slot, row and column. For $G$ on $n$ vertices, can $Z_G$ be a projection of such a polynomial for a concise tensor of side $n+o(n)$ with finite geometric stabilizer modulo scalars, using only variables, zeros and ones?}
\topic{D9}{Determinants and witnesses}{QUESTIONS 191--195}{The polytope of possible answers}
For $H\le S_n$ let $P(H)$ be the convex hull of its permutation \emph{matrices}. This is exactly the convex hull of the exponent vectors of $Z_G$ when $H=\operatorname{Aut}(G)$. Its extension complexity is the least number of inequalities in a polyhedron projecting affinely onto it. A small description supports optimization of arbitrary assignment scores. The competing descriptions by grammars, lifts and monotone computations are discussed in \cite{DJOT,DProj}. For the role of treewidth in a related polytope see \cite{DCorr}. The variables here are the assignments themselves.
\lit{191}{Even permutations}{Does $P(A_n)$ have polynomial extension complexity \cite[Problem 28]{DJOT}? This is the matrix version of the parity restriction. Replacing each matrix by its product with the column $(1,2,\ldots,n)^{\mathsf T}$ loses the ability to specify arbitrary assignment costs.}
\q{192}{Treewidth without degree}{Is there a bound $f(k)n^{O(1)}$ for the extension complexity of $P(\operatorname{Aut}(G))$ on connected graphs of treewidth $k$, with unrestricted vertex degrees? A tree of bags can describe a graph economically while an automorphism need not preserve that particular tree.}
\q{193}{Exponential cost in cubic graphs}{Are there explicit connected cubic graphs on $n$ vertices for which $P(\operatorname{Aut}(G))$ has extension complexity $2^{\Omega(n)}$? A construction via pairwise correlations needs to preserve a linear exponent after all vertices used to enforce consistency have been counted.}
\q{194}{Primitive symmetry}{For the permutation action of $S_r$ on the two-element subsets of $[r]$, does its permutation-matrix polytope have extension complexity $2^{\Omega(r\log r)}$? The trivial lift uses $r!$ coefficients. The target asks whether even an arbitrary nonsymmetric lift must retain that logarithmic factor in the exponent.}
\q{195}{A binary tensor polytope}{Take the convex hull over $\mathbb R$ of the triples of binary matrices stabilizing a concise side-$n$ tensor over $\F_2$, using ordinary zero-one coordinates. Can an explicit family attain extension complexity $2^{\Omega(n^2)}$? The exponent is measured by the number of matrix entries.}
\topic{D10}{Determinants and witnesses}{QUESTIONS 196--200}{Can one certificate survive?}
A language is in $\mathsf{UP}$ if a polynomial-time verifier accepts exactly one polynomially bounded word on each yes instance and none on each no instance. The corresponding condition for the complement defines $\mathsf{coUP}$. Signed counts allow cancellations \cite{DSPP,DSigned}. A unique word at the highest attainable score can still leave many accepted words at lower scores \cite{DMax}. Think of a verifier that guesses a subgroup of the stabilizer. Verifying preservation generator by generator says little about whether a larger subgroup was missed. Here the tensor field is explicit and finite.
\q{196}{Unambiguous comparison}{Is ordinary three-tensor isomorphism in $\mathsf{UP}$? A particularly useful verifier would decode its sole accepting word to an actual comparison. It must handle the zero tensor and repeated direct summands as well as tensors whose only symmetries are scalar.}
\q{197}{A negative answer}{Is ordinary TI in $\mathsf{coUP}$? Seek a unique, polynomially checkable certificate for an empty transporter. Compare \here{105}, which allows competing certificates and fixes the field.}
\q{198}{Order without ambiguity}{Is there a polynomial-time verifier that, on every input tensor, accepts exactly one word and decodes it to the order of its ordinary stabilizer over the input field in binary? The word may contain auxiliary data, so uniqueness must include the justification for the order.}
\q{199}{A bounded component group}{Suppose the geometric stabilizer is smooth with at most two connected components, and no decomposition is given. Is ordinary comparison on this promise in $\mathsf{UP}\cap\mathsf{coUP}$? A second component could change both the count and the field of definition of a witness.}
\q{200}{A unique volume certificate}{Is special-linear TI in $\mathsf{UP}$ relative to an ordinary TI decision oracle? Even an affirmative reply for ordinary equivalence leaves a possible coset of determinant triples. The verifier must single out one successful transcript when the coset contains $(1,1,1)$.}
\clearpage
\renewcommand{\running}{References}
\pdfbookmark[0]{References}{refs}
\renewcommand{\refname}{\sffamily\color{ink}References}

\end{document}